\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={The minimum number of variables in a rational diagonal},pdfsubject={Monodromy and diagonal grade},pdfkeywords={rational diagonals, monodromy, differential Galois groups, p-curvature}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\Delta}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\partial}

\newcommand{\gr}{\operatorname{gr}}
\title{The minimum number of variables\\in a rational diagonal}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $d$ be the greatest power of the logarithm at zero among the
solutions of the minimal differential equation of a nonrational
diagonal. Harder and Kramer-Miller showed that a rational presentation
needs at least $d+2$ variables. We prove that $d+2$ suffice, as
conjectured by Hassani, Maillard and Zenine, without an irreducibility
or self-duality assumption. The minimum for algebraic inputs is $d+1$.
Over a number field this is also the nilpotence index of the
$p$-curvature at almost every prime. The proof replaces the original
cycle by tori on boundary strata with the same period. An exterior
power argument makes the replacement possible on the minimal
solution space. In particular a rational diagonal is algebraic
if and only if the minimal equation has a logarithm-free basis at
zero. This makes the local algebraicity test of Bostan, Salvy and
Singer unconditional for rational diagonals.
\end{abstract}



\section{Introduction}

How many variables does a diagonal need? A presentation gives
an upper bound, often a poor one. We show that the exact minimum
for a nonrational diagonal can be read from a single local
monodromy matrix of its minimal differential equation.

For a number field $K\subset\C$ and $R\in K[[x_1,\ldots,x_m]]$ put
\[
 \D R(t)=\sum_{n\ge0}[x_1^n\cdots x_m^n]R\,t^n .
\]
Write $\mu(f)$ and $\alpha(f)$ for the least $m$ allowing $f=\D R$
with $R$ rational and algebraic, respectively, over the corresponding
rational function field. We require a power series at the origin,
with a denominator nonzero there in the rational case. The diagonal
grade of Harder and Kramer-Miller \cite{HK} is $\mu(f)-1$.

Use the monic scalar equation of least order over $\C(t)$ annihilating
$f$. For a series over $K$ the order is unchanged over $K(t)$.
Indeed, after fixing bounds on order and polynomial degrees, the
coefficient equations are linear over $K$ and finitely many rows span
their row space. Monic normalization then gives the same equation by
uniqueness.

For a regular singular equation write $N$ for the logarithm of the
unipotent part of monodromy around zero and put
\[
                     d(f)=\max\{j\ge0:N^j\ne0\}.
\]
This is the largest logarithmic degree on the whole solution space,
including solutions with fractional exponents. The Taylor series $f$
itself contains no logarithm.

Hassani, Maillard and Zenine \cite[\S1.2, (3)]{HMZ} predict the
rational minimum in the self-dual setting. Harder and Kramer-Miller
\cite{HK} proved the lower bound. The following theorem gives the
converse for Taylor diagonals.

\begin{theorem}\label{th:main}
Let $f$ be a nonrational diagonal of a rational function over $K$.
Write $d=d(f)$. Then
\[
                   \mu(f)=d+2,\qquad \alpha(f)=d+1 .
\]
The same equalities hold for rational diagonals over $\C$. The greatest logarithmic degree
at any other point, including infinity, is at most $d$. For all but
finitely many finite places of $K$ the $p$-curvature of the minimal
equation has nilpotence index $d+1$.
\end{theorem}

A nonzero rational function has both minima one, logarithmic degree
zero and zero curvature at good primes. For a nonrational algebraic
function the minima are two and one. More generally the theorem
shows that a rational diagonal is algebraic as soon as the whole
minimal equation has no logarithms at zero. This gives the diagonal
case of the log-free criterion discussed by Bostan, Salvy and Singer
\cite[Conjecture~10(3) in the preprint]{BSS}. Their question concerns
all globally bounded D-finite series over $\Q$. For rational
diagonals this removes the hypothesis on the algebraic output
of their Algorithm~3 (Corollary~\ref{cor:logfree}).

\subsection{Why the converse is a question about one cycle}

For a small example consider the equality
\[
 \D_{x,y,z,w}\frac{1}{(1-xz)(1-w(1+x)(1+z)(1+y)^2)}
 =
 \D_{x,y,u}\frac{1}{1-u(1+x)^2(1+y)^2}.
\]
On the left the coefficient at index $j$ is
$\binom{2j}{j}\sum_{r=0}^j\binom jr^2$, and the sum is the
coefficient of $X^j$ in $(1+X)^{2j}$. The right side gives
$\binom{2j}{j}^2$ directly. One variable has disappeared by
Vandermonde's identity. The logarithm of the Legendre period
in Section~\ref{sec:ell} shows that three variables are necessary.

In general start with $n+1$ variables. Eliminating one by setting the product
equal to $t$ leaves a period on a real $n$-torus. A circle around
a boundary divisor can be integrated out by a residue. If $h$ of
the circles have this form, the remaining integral uses $n-h$
angles. One more coordinate records the base parameter and another
turns an algebraic germ into a rational one. We need $h\ge n-d$.

The original torus can have no such circles at all. Moreover the
ambient cohomology can have longer logarithms than the equation
of the one period we want to preserve. Our argument uses two
increasing filtrations. The limit weight $M$ recognizes the small
tori. The ordinary weight $W$ counts how many of their circles
come from the boundary. The period lives on a quotient of the
span of continuations of the original cycle. We show that this
quotient keeps the two filtrations compatible, by testing the
determinants of its defining subspaces. A lift at both required
weights then gives a sum of tori representing exactly the original
function.

Christol \cite{Chr90,Chr15} related solutions of minimum monodromy
weight to rational diagonals, notably in \cite[\S4.2, Corollary~30]{Chr15}.
Jordan \cite[\S\S6--7]{Jordan} uses expansions at nodes for
non-resonant hypergeometric series of height two. Here the question
is how far to descend in the boundary of an arbitrary given
presentation, including when the minimal equation is reducible.
The passage between algebraic and rational inputs is related to
Denef and Lipshitz \cite{DL} and \cite[Lemma~3.2 in the preprint]{HK}.
We give the required coefficient construction in local coordinates.

\subsection{Examples with the same minimum and different symmetries}

We call the equation irreducible if its operator has no factorization
into operators of positive order over $\C(t)$. Self-duality means an
isomorphism of the differential module with its dual, equivalently
a nondegenerate invariant bilinear form on the solution space for the
differential Galois group. We use sign $+1$ for a symmetric form and
$-1$ for an alternating form.

The second prediction, equation (4) of \cite[\S1.5]{HMZ},
concerns a minimal representation with irreducible denominator and
an irreducible minimal operator homomorphic to its adjoint. It predicts
symplectic type for odd $\mu$ and special orthogonal type for even
$\mu$. Newton \cite{Newton} has reported counterexamples
using quaternionic twists, with both form types at each minimum
$m\ge3$. We include the following family to illustrate what the
minimum detects and to compare the full curvature partitions.
The examples below have numerator one. We discuss the variable
conventions of \cite[\S1.3]{HMZ} in Section~\ref{sec:period}.

\begin{theorem}[Examples of the phenomenon reported by Newton]\label{th:sign}
For every $m\ge3$ there are two rational diagonals over $\Q$ with
$\mu=m$, $\alpha=m-1$ and $d=m-2$. Each has a representation
$1/Q$ in $m$ variables with $Q(0)=1$ and $Q$ absolutely irreducible.
Their minimal equations are irreducible and self-dual. With
$q=m-2$, their data are as follows.
\[
\begin{array}{c|c|c|c}
\text{diagonal}&\text{order}&\text{block lengths at zero}&
 \text{sign}\\ \hline
 E^q&q+1&q+1&(-1)^q\\
 B_kE^q&2(q+1)&q+1,\ q+1&(-1)^{q+1}
\end{array}
\]
Here $E$ is given in \eqref{eq:E} and $B_k$ in \eqref{eq:B}.
The local monodromy at zero is unipotent. In each row the space
of invariant bilinear forms is one-dimensional and the determinant
character is trivial. For each fixed $m$, the second row has
exactly $4k+5$ points of nontrivial local monodromy for $k\ge1$.
Distinct $k$ thus give inequivalent representations even up to
M\"obius changes of variable.
\end{theorem}

Both rows give equality in (3) of \cite{HMZ}, and the second
contradicts (4) for every $m\ge3$. Thus for $m=3$ the second row is orthogonal of order four, and for
$m=4$ it is symplectic of order six. Here orthogonal type means containment in a special orthogonal
group, with no assertion of equality. Bostan, Boukraa,
Maillard and Weil \cite{BBMW} studied this distinction in families of
diagonals with severe restrictions on the monomials of the denominator.
Our denominators have higher degrees. The distinction between the two
rows is visible in the multiplicity of the longest block. A single
block of maximal length forces the sign. Two blocks of that length
allow an alternating pairing between them.

The common factor is the normalized Legendre period
\begin{equation}\label{eq:E}
        E(t)=\sum_{n\ge0}\binom{2n}{n}^{\!2}(t/16)^n .
\end{equation}
Unless indicated otherwise, products and powers are ordinary ones.
The exact counts extend beyond the irreducible examples.

\begin{theorem}\label{th:count}
Let $q\ge1$ and let $0\ne h\in K[[t]]$ be algebraic over $K(t)$.
For $f=hE^q$ one has
\[
           d(f)=q,\qquad \alpha(f)=q+1,\qquad \mu(f)=q+2 .
\]
The same minima hold over $\C$. If the branches of $h$ span a
space of dimension $b$ over $\C$, the minimal equation has order
$b(q+1)$. At all but finitely many finite places its $p$-curvature
has $b$ nilpotent blocks of length $q+1$ over an algebraic closure
of the residue function field.
\end{theorem}

For example, $h=1+\sqrt{1-t}$ gives a reducible equation.
The two branches span the constant function and $\sqrt{1-t}$.
Their sum and difference separate the two summands of the solution
space, although the initial series is a single product.
In particular no irreducibility assumption enters the counts.

Two features of the construction explain the counts. First, each
copy of $E$ uses one constant-term variable. All copies can share
one square root, and residue extraction uses just one extra
variable even when the multiplier has several branches through
the same value. Second, a finite covering
makes the multiplier single-valued, while every such covering
retains the two independent unipotent directions of the Legendre
equation. It therefore retains the longest logarithm. For the second
row of Theorem~\ref{th:sign} we choose the multiplier so that its
branches themselves carry an alternating form.

Sections~\ref{sec:period}--\ref{sec:extract} prove the variable
formula. Section~\ref{sec:applications} treats powers, the
coefficients of the highest logarithms and a procedure for finding
a minimum presentation. Section~\ref{sec:arith} proves the curvature
formula. Readers interested in the parity question may go directly
to Sections~\ref{sec:ell}--\ref{sec:poly}, using only the known
lower bounds from Section~\ref{sec:period}. For three variables even
these can be replaced by an elementary residue argument.

\section{The period and the lower bounds}\label{sec:period}

We use the monodromy bound of Harder and Kramer-Miller
\cite[Theorem~2.5 and Corollary~2.6 in the preprint]{HK}. For a
diagonal of an algebraic series in $a$ variables the largest
unipotent block at zero has length at most $a$. For a rational
input in $m\ge2$ variables the bound is $m-1$. In their notation
the variables are indexed from zero and the nilpotence index is
the first vanishing power, hence $d+1$. A one-variable rational
input is rational and has no logarithm. We recall the proof to
specify the period space and the parameter convention. In the
rational case the diagonal is the period
\[
 \frac{1}{(2\pi i)^n}
 \int_{|z_i|=\epsilon_i}
 R\left(\frac{t}{z_1\cdots z_n},z_1,\ldots,z_n\right)
                 \prod_{i=1}^n\frac{dz_i}{z_i},\qquad n=m-1.
\]
For small fixed radii and then sufficiently small $t$, expansion
on the torus proves the identity. One may also work on a punctured
sector after a finite change of parameter, provided the torus avoids
the poles and defines the stated germ.

Here is the argument of \cite{HK} in this setting. On the complement
of the poles in the torus the integrand is a regular top form.
Integration on a transported cycle kills exact forms by Stokes'
theorem and commutes with the Gauss--Manin derivative. Indeed
differentiating in a local trivialization gives the derivative of
the form up to a Lie derivative from the motion, which is exact
on a closed form. Hence the cyclic space of derivatives of the
period is a quotient of the cyclic space of its cohomology class.
Deligne's open local monodromy theorem
\cite[Theorem~14.3]{Katz} gives regular singularities and bounds
the block length on degree $n$ cohomology by the number of nonzero
terms
\[
             H^j(X,\Omega_X^{n-j}(\log D)),\qquad 0\le j\le n,
\]
on a smooth proper compactification with normal crossings boundary
over a finite extension of the function field. In the rational case
$X$ is rational, so $H^n(X,\mathcal O_X)=0$ for $n>0$.
Equivalently by duality there is no regular top form, since its
pullback to projective space is regular off codimension two, hence
regular everywhere. Only $n$ terms remain. For an algebraic
integrand one passes to a finite cover and allows all $n+1$ terms.
More explicitly, remove the discriminant and leading coefficient
loci of a separable equation before lifting the torus. One can
choose small radii so that the first nonzero coefficient in $t$
of each excluded Laurent polynomial has a unique dominant monomial
on the torus. Take radii $\epsilon_i=\epsilon^{w_i}$ with generic
positive weights and then $\epsilon$ small. For still smaller $t$
the torus avoids those loci. The convergent power series branch
selects a single sheet all along it, giving a closed lifted cycle.
The bounds pass to subquotients and duals.

In particular the bounds apply at every point of the base.
For algebraic functions of the base parameter as coefficients in
the rational integrand, pass to a finite covering curve. For a
Taylor germ represented by such a period the same block bound
persists on the original line. Indeed over the punctured line the
direct image of the connection is a sum over the sheets locally.
A common positive power of a loop fixes all sheets and acts on each
by the corresponding lifted loop. Its largest block is bounded by
the same number. Evaluation on one chosen sheet is a differential
map to germs, so the cyclic module of the period is a subquotient.
This covers the parameter rescalings in \cite[\S1.3]{HMZ} whenever
the resulting expression defines the indicated period. Rational powers of the torus
coordinates can likewise be cleared by a finite power substitution
in each independent coordinate, using the normalized integral on
the covering torus for constant-term extraction.

\subsection{The part of cohomology seen by one period}\label{sec:cyclic}

For any nonzero rational diagonal the span of the continuations is the full
minimal solution space. To prove this, form the monic Wronskian
equation on a basis of that span. Its coefficients are single-valued
because continuation changes basis by a constant matrix. They are
meromorphic at the omitted points as well. Indeed the period argument
above gives regular singularities and quasi-unipotence. After a finite
power substitution each germ is a polynomial in the local logarithm
with meromorphic coefficients. To see this, multiply the column of
germs by $\exp(-N\log z/(2\pi i))$ in a local coordinate $z$ with
unipotent monodromy. The result is single-valued and has at most
polynomial growth by regular singularity, hence is meromorphic.
Each Wronskian ratio is thus rational in $\log z$ over the meromorphic
germs. Invariance under translation by $2\pi i$ makes it constant
in that indeterminate, since a nonconstant rational function cannot
have a nonzero period. Descent through the power substitution gives
meromorphic coefficients downstairs. They are therefore rational on
the sphere. Minimality proves the spanning assertion.

Fix a presentation $R=P/Q$ in $n+1$ variables with $Q(0)\ne0$.
We shall work over the sphere with finitely many points deleted,
including zero and infinity. Write $U$ for this base and
\[
 X_t=\{x_0\cdots x_n=t,\ Q(x)\ne0\},\qquad
 \omega=R(x)\,d\log x_1\wedge\cdots\wedge d\log x_n .
\]
For $|t|$ small put $\gamma_t=\{|x_i|=|t|^{1/(n+1)}\}$ in $X_t$,
oriented by the arguments of $x_1,\ldots,x_n$. Direct expansion
gives
\begin{equation}\label{eq:period}
             f(t)=(2\pi i)^{-n}\int_{\gamma_t}\omega.
\end{equation}
Indeed each angular integration equates one exponent to the
exponent of $x_0$.

Fix a reference fibre near zero along a ray. Use the space
\[
                    H=H_c^n(X_t,\Q)
\]
for cycles. Its pairing with $H^n(X_t,\Q)$ has values in $\Q(-n)$
of weight $2n$. This convention identifies compact middle cycles
with their Poincar\'e duals, with no further change of weight in
the notation. On complexifying, let $A$ be the span of all
continuations of $\gamma$. Let $B\subset A$ consist of cycles on
which the normalized period of $\omega$ vanishes as a germ.
Continuation of the zero germ is zero, so $A$ and $B$ are stable
under the entire fundamental group of $U$. By the spanning
argument above the period map gives an equivariant identification
\begin{equation}\label{eq:AB}
                  S=A/B=\text{solution space of the minimal equation}.
\end{equation}
Deleting more points of $U$ does not change these spaces. In
particular we may shrink $U$ to obtain smooth families of all
strata used below.

\section{A simultaneous lift for two weights}\label{sec:det}

\subsection{Geometric input and conventions}

We state the inputs from mixed Hodge theory to distinguish what
holds for geometric objects from what must be proved for $A,B$.
We use Deligne's weight filtration and strictness
\cite{DelII,DelIII}, the limit and fixed part theorems for
admissible graded-polarizable variations on curves
\cite{SZ,Andre}, and Saito's functorial mixed Hodge structures on
direct images and nearby cycles \cite{Saito,Schnell}. Here are the
precise properties needed.

\begin{enumerate}
\item Cohomology and compactly supported cohomology of the
families in question give admissible variations after shrinking
the base. The original weight filtration $W$ is flat. For smooth
proper fibres $H^j$ is pure of weight $j$. The category admits tensor
products, exterior powers and duals. Morphisms are strict, meaning
that the image of each filtration step is its intersection with
the image of the whole space.
\item At a puncture take a finite power cover to make the monodromy
unipotent and identify the limit vector space along a fixed ray.
Limit is an exact tensor functor with values in mixed Hodge
structures. Write $M$ for the weight filtration there. Each $W_w$
is a subobject at the limit. The logarithm $N$ preserves $W$,
lowers $M$ by two, and for $r\ge0$ satisfies
\begin{equation}\label{eq:relative}
 N^r:\gr^M_{w+r}\gr^W_w H
           \ \xrightarrow{\ \sim\ }\ \gr^M_{w-r}\gr^W_w H .
\end{equation}
We omit Tate twists in identities of vector spaces. Taking a further
power multiplies $N$ by a positive integer and leaves $M$ unchanged.
Here $\gr^F_j=F_j/F_{j-1}$ for an increasing filtration $F$.
\item Global flat sections form a constant subvariation, also after
a finite \'etale base change. In particular on this fixed part the
two induced weight filtrations coincide. This is the mixed fixed
part theorem of Steenbrink and Zucker \cite[4.19]{SZ}, as used for
tensors in \cite[\S5, proof of Theorem~1]{Andre}. In the mixed Hodge module description
the evaluation comes from pulling back degree-zero cohomology of
the base with coefficients in the variation. Its underlying map of
local systems includes precisely the invariant vectors.
\end{enumerate}

We use intersection filtrations on subspaces and image filtrations
on quotients. The difficulty with \eqref{eq:AB} is that a complex
invariant subspace need not itself underlie a subvariation. Even
two separate lifts need not have a common representative. For
example, in a plane let $M_0$ and $W_0$ be the two coordinate lines
and quotient by their diagonal. Both lines surject, while their
intersection is zero.

\begin{lemma}\label{lem:lift}
Let $H$ be the fibre of such a variation on a punctured sphere.
If $B\subset A\subset H_\C$ are global monodromy invariant subspaces,
then \eqref{eq:relative} holds on $S=A/B$ with the induced
filtrations. For every $w,i$ the map
\[
                W_w A\cap M_i A\longrightarrow W_w S\cap M_i S
\]
is surjective.
\end{lemma}
\begin{proof}
A determinant measures the sum of the jumps of a filtration. For a
filtered subspace $C$ put
\[
                e_F(C)=\sum_j j\dim\gr^F_j C .
\]
This is the first index of $\det C$ in the exterior power of the
ambient space. Indeed a basis adapted to $F$ on $C$ extends to one
on the ambient space, and the weights of its factors add in the
wedge.

For each global invariant $C$ we claim that
\begin{equation}\label{eq:det}
                          e_M(C)=e_W(C).
\end{equation}
The character on $\det C$ has finite image. Finitely many puncture
loops generate the fundamental group of the punctured sphere, and
quasi-unipotence makes their determinants on $C$ roots of unity.
Pass to the finite \'etale cover killing the character. A generator
of $\det C$ is now a global flat vector in the exterior power. The
space of complex invariants is the complexification of the rational
invariants, since these are kernels of rational linear equations.
Strictness for the inclusion of the entire fixed part both at the
fibre and at the limit puts our vector at the same index for $W$
and $M$. No Hodge structure on the individual complex line is
required. This proves \eqref{eq:det}, also for invariant subspaces
of each pure variation $\gr^W_w H$.

Consider $C_w=\gr^W_w C$ inside $\gr^W_w H$. There are two ways to
filter it by $M$. Let $P_i$ be the image in $C_w$ of
$C\cap W_w H\cap M_i H$, and let $Q_i$ be the intersection of
$C_w$ with $M_i\gr^W_w H$. Then $P_i\subseteq Q_i$ and
\[
 e_P(C_w)-e_Q(C_w)=\sum_i(\dim Q_i-\dim P_i)\ge0.
\]
All sums of differences are finite. Applying \eqref{eq:det}
inside the pure grade gives $e_Q(C_w)=w\dim C_w$.

Any two filtrations on one vector space admit a common adapted
basis. Choose on each grade of the first a basis adapted to the
second and lift at the first possible index of the second.
Subtraction in descending order of the first index proves the
assertion. Applied on $C$ this gives
\[
 e_M(C)=\sum_w e_P(C_w)\ge\sum_w w\dim C_w=e_W(C).
\]
The two ends agree by \eqref{eq:det}. Every dimension deficit is
therefore zero. In particular $P_i=Q_i$ at each pair of indices.

The isomorphisms \eqref{eq:relative} now restrict to injections on
$C_w$, since $C$ is stable under $N$. Write $a_j=\dim\gr^M_j C_w$.
For $r>0$ we have $a_{w+r}\le a_{w-r}$, whereas
\[
     \sum_{r>0}r(a_{w-r}-a_{w+r})=w\dim C_w-e_Q(C_w)=0 .
\]
Every injection is an isomorphism.

Use this argument for $A$ and $B$. Inside each $\gr^W_w H$ choose
a basis adapted to $M$ respecting the flag $B_w\subset A_w$,
by extending bases successively on each $M$ grade. Lift each
vector in its designated space at its first $M$ index, possible
by $P=Q$. The resulting basis respects both filtrations and both
subspaces. Passing to the quotient now gives simultaneous
surjectivity and identifies the double grades with the quotients
of the double grades. The isomorphisms descend as well.
\end{proof}

\begin{corollary}\label{cor:lift}
If $N^{d+1}=0$ on $S$, every class in $M_0 S$ has a representative
in $A\cap M_0 H_\C\cap W_d H_\C$.
\end{corollary}
\begin{proof}
By \eqref{eq:relative} all $M$ indices on $\gr^W_w S$ lie in
$[w-d,w+d]$. Thus $M_0 S\subset W_d S$ and the lemma applies.
\end{proof}

The distinction between global and local invariance matters even
in dimension two. On the first cohomology of a degenerating elliptic
curve with one nontrivial unipotent block the fixed line of that
loop has $M$ index zero and $W$ index one. The exterior power test
uses all punctures before passing to the limit at one of them.

\section{Which tori represent the two weights?}\label{sec:tori}

Compactify the graph of $x\mapsto x_0\cdots x_n$ and take a
resolution of the pair consisting of the boundary and the fibre
over zero. We use resolution in characteristic zero with the
simple normal crossings locus preserved \cite{Resolve}. More
explicitly one first resolves the ambient space off its smooth
locus and then resolves the reduced divisor, preserving the locus
where the pair already has simple normal crossings. The graph in
affine space is smooth. At $x=0$ the polar divisor is absent
and the central fibre is the union of the coordinate hyperplanes,
so that chart is unchanged. Work over algebraic constants for all
components, shrinking the punctured base as necessary. All choices
use at most a finite extension of the field of definition.

Write $Z$ for the resulting smooth total space, proper over a
neighborhood of zero, and $D$ for the reduced horizontal boundary.
Thus $X_t=Z_t\setminus D_t$ nearby. The reduced central fibre and
$D$ together have simple normal crossings. A component is vertical
if it lies over zero and horizontal if it dominates the base.
The distinction depends only on the map to the base. In particular,
if an exceptional divisor $P$ over a pole has $\ord_P(t)>0$,
then $P$ misses every nearby fibre. Its equation occurs in the
monomial for $t$, with exponent $\ord_P(t)$. It supplies no deleted
divisor on $Z_t$. A pole along $P$ affects the Laurent expansion
in Section~\ref{sec:extract}, but gives no horizontal circle.
Conversely a horizontal polar divisor may meet the central fibre
without being a component of it.
At a point where $v$ vertical and $h$ horizontal components meet,
with $v+h=n+1$, there are \'etale coordinates with
\begin{equation}\label{eq:chart}
       t=y_1^{a_1}\cdots y_v^{a_v},\qquad
       D=\{z_1\cdots z_h=0\},\qquad a_i>0.
\end{equation}
A unit in the first equation is absorbed by adjoining a root of order $a_1$
 of the unit \'etale locally. Fix small radii compatible with
$t$ and take one component of the angular locus. This is a compact
real $n$-torus in $X_t$. We call it a local torus. Its class is
unchanged when we vary the radii continuously on the same component,
since the possible log radii form a convex set. Orientations may
be fixed either way, with signs included in linear combinations.

\begin{proposition}\label{prop:tori}
For $H=H_c^n(X_t,\Q)$ one has $M_{-1}H=0$ and, for $0\le l\le n$,
\[
 M_0H\cap W_l H=
 \operatorname{span}\{\text{local tori with at least } n-l
                         \text{ horizontal circles}\}.
\]
\end{proposition}

We prove this in three steps. First, a local torus always has
limit weight at most zero. Second, the bottom limit weight in
the middle degree of a proper fibre is generated by tori.
Finally we apply the proper calculation on each horizontal
intersection and put back its normal circles.

\subsection{The local calculation}

The restriction from the limit of $H^n(X_t)$ to the cohomology of
the local nearby open fibre at \eqref{eq:chart} is a morphism of
mixed Hodge structures. We recall the precise comparison used
here. Let $j$ include the open family over the punctured base
into $Z$. Take the nearby cycles of $Rj_*\Q$, with the unshifted
topological convention. Proper direct image identifies the
hypercohomology on the central fibre with the limit of ordinary
cohomology. Restriction to the stalk gives the stated map. These
are the proper direct image, nearby cycle and point pullback
operations of \cite{Saito}, with their underlying rational
complexes. See also \cite[\S1 of the preprint]{DS} on normal
crossings and limit cohomology. Using the direct image before
taking nearby cycles keeps the deleted horizontal components in
the calculation.

The local target in degree $n$ is a sum of copies of $\Q(-n)$.
For a verification use the model \eqref{eq:chart} on affine space
with the $z$-hyperplanes removed. Compactify its graph over the
base retaining the chart and take the same direct image from
the open family. The preceding proper comparison applies to this
model as well. Its global nearby fibres are disjoint unions of
algebraic $n$-tori. An integral monomial change of coordinates
and a power base change trivialize them, so the limit in degree
$n$ is a sum of $\Q(-n)$'s. Restriction to a small polydisc is an
isomorphism on cohomology. Indeed the angular components are the
same and on each the log radii vary over a nonempty convex set,
both globally and locally. This proves the assertion as a mixed
Hodge statement. The \'etale chart identifies the stalks since
the comparison is local and the chart is analytically an
isomorphism near the chosen point.

Consequently integration over any angular component kills
$M_{2n-1}H^n_{\lim}(X_t)$. In the duality pairing with values in
$\Q(-n)$ its annihilator is $M_0H$. In particular the original
$\gamma$ in \eqref{eq:period} belongs to $M_0H$.

\subsection{Proper fibres}

Consider a smooth proper fibre $Y_t$ of dimension $q$ with smooth
total model and normal crossing central divisor, possibly with
multiplicities. We claim
\begin{equation}\label{eq:proper}
 M_0 H^q(Y_t)=\im N^q
     =\operatorname{span}\{\text{tori at }(q+1)\text{-fold
        vertical intersections}\}.
\end{equation}
Use the spectral sequence for the nearby-cycle complex $\psi$,
\[
 H^i(Y_0,\mathcal H^j\psi)\ \Longrightarrow\ H^{i+j}(Y_t).
\]
At a point on $r$ vertical components the local fibre retracts onto
a finite union of $(r-1)$-tori. A power of monodromy fixes their
components and acts by translations on the angles. There are only
finitely many multiplicity patterns. Hence a common $T^e$ acts
trivially on every cohomology sheaf, as can be checked on stalks.
It acts trivially on the associated grades of the resulting
decreasing filtration $F$ by $i$. Thus $T^e-I$ takes $F^i$ into
$F^{i+1}$, as does its finite logarithm. In degree $q$ we obtain
$N^{q+1}=0$ and $N^q F^1=0$.

Here $F^1$ is the kernel of the edge map to
$H^0(Y_0,\mathcal H^q\psi)$. The target is supported on the
$(q+1)$-fold intersections. A class restricts to zero exactly
when its integrals on all the indicated tori vanish. Since $N$
is skew-adjoint for the middle pairing, $\im N^q$ lies in the
annihilator of $F^1$, the span of the Poincar\'e duals of the
tori. Skew-adjointness follows by differentiating the pairing
identity for integer powers of $T^e$, polynomial in the exponent.
Conversely the local calculation puts each torus in $M_0$.
Purity of weight $q$, \eqref{eq:relative} and $N^{q+1}=0$ give
$M_{-1}=0$, $M_{2q}=H^q(Y_t)$ and $M_0=\im N^q$. This proves
\eqref{eq:proper}, including dimension zero.

\subsection{The horizontal circles}

Order the horizontal components and write $D_I$ for their
intersection over indices in $I$, with $D_\varnothing=Z$. On a
smooth fibre use the complex
\begin{equation}\label{eq:boundary}
 \Q_{Z_t}\longrightarrow\bigoplus_{|I|=1}\Q_{D_{I,t}}
       \longrightarrow\bigoplus_{|I|=2}\Q_{D_{I,t}}
       \longrightarrow\cdots
\end{equation}
in columns starting at zero, with alternating restriction and
closed direct images understood. At a boundary point the augmented
simplex on the components through it is exact. Thus this resolves
extension by zero from $X_t$ and gives
\[
 E_1^{h,q}=\bigoplus_{|I|=h}H^q(D_{I,t})
                 \ \Longrightarrow\ H_c^{h+q}(X_t).
\]
This is the compact-support weight calculation of \cite{DelIII}.
It works over the smooth base by the same complex of proper
strata. The first page has pure weight $q$ along each row,
as does its row cohomology. Higher differentials vanish by weights.
Thus the filtration from columns at least $h$ in degree $n$
is $W_{n-h}$, with grades the indicated row cohomology. Taking
limits is exact and the maps remain strict for $M$.

On $h+q=n$ the proper strata have dimension $q$. Their total
spaces are smooth with normal crossing central fibres. Formula
\eqref{eq:proper} implies $M_{-1}=0$ and $M_{2q}$ exhaustive on
each such term, hence on its subquotient $\gr^W_q H$. In particular
$M_{-1}H=0$. It remains to lift the tori through the relations in
\eqref{eq:boundary}.

Put $D_I^\circ=D_I\setminus\bigcup_{j\notin I}D_j$ for horizontal
indices $j$. The summands indexed by $J\supseteq I$ form a
subcomplex. After a shift by $h=|I|$ and the corresponding
orientation signs it is the same resolution on $D_I$ for its
open stratum. Inclusion gives
\begin{equation}\label{eq:tube}
       H_c^{n-h}(D_{I,t}^{\circ})\longrightarrow W_{n-h}H.
\end{equation}
In the leading column one forgets supports in the $I$ summand.
On cycles the map takes successive normal circles. For a single
component this is the open-closed connecting map. In a normal
disc it sends the class of the centre to the generator of
$H_c^1$ of the punctured disc, dual to the circle. Equivalently
a cutoff equal to one near the centre has differential supported
on an annulus and pairs with $d\log z$ by $\pm2\pi i$.
Taking products of the normal discs gives the asserted map
with sign fixed by the order of the components.

At a $(q+1)$-fold vertical intersection on $D_I$, already
$q+1+h=n+1$ components meet. No further horizontal divisor can
pass through the centre. Each torus of \eqref{eq:proper} thus
lies in the open stratum and gives a compact cycle there.
Its image under \eqref{eq:tube} is exactly a torus in
\eqref{eq:chart}. It belongs to $W_q$ by construction and to
$M_0$ by the local calculation. This proves one inclusion.

For the reverse inclusion fix $q$ and put $h=n-q$. In the row
of weight $q$ write
\[
 U=E_1^{h-1,q}\xrightarrow{\delta_-} V=E_1^{h,q}
      \xrightarrow{\delta_+} R=E_1^{h+1,q},
 \qquad K_q=\ker\delta_+,\quad J_q=\im\delta_- ,
\]
with absent terms zero. The projection $\pi_q$ from $W_qH$ to
$\gr_q^W H=K_q/J_q$ takes a cocycle in columns $\ge h$ to
the class of its leading column. Indeed that column is closed
for the internal differential, and its alternating restriction
is an internal coboundary by the next cocycle equation. Changing
the leading class by $\delta_- u$ does not change its image.
Concretely, represent $u$ by an internally closed cochain in
column $h-1$. Its total coboundary begins in column $h$ with
the alternating restriction, up to sign. The identification with
the grade uses degeneration at $E_2$.

Let $x\in M_0H\cap W_qH$. Strictness of $K_q\to K_q/J_q$
and of $K_q\hookrightarrow V$ gives a representative
$v\in K_q\cap M_0V$ of $\pi_q(x)$. By \eqref{eq:proper} write
$v=\sum_i c_i v_i$, each $v_i$ a proper torus class in one
summand. In fact each $v_i$ separately restricts to zero on
every deeper horizontal stratum, since its dual class can be
supported in a small neighborhood disjoint from them. Let $x_i$
be the tube of its open-stratum class. The leading-column
description of \eqref{eq:tube} gives $\pi_q(x_i)=[v_i]$,
with orientations chosen consistently. Thus
\[
 \pi_q\Bigl(x-\sum_i c_i x_i\Bigr)=[v]-\sum_i c_i[v_i]=0 .
\]
The difference remains in $M_0$ and belongs to $W_{q-1}$.
In particular two choices differing by a row boundary need only
agree modulo $W_{q-1}$, which is exactly the error handled at
the next step. Starting at $q=l$ and stopping at $W_{-1}=0$
uses $n-q\ge n-l$ horizontal circles throughout. This proves
Proposition~\ref{prop:tori}.

\section{From local periods to power series}\label{sec:extract}

In \eqref{eq:chart} put $a=(a_1,\ldots,a_v)=g b$, where
$g=\gcd_i a_i$ and $b$ is primitive. Extend $b$ to a basis of
$\Z^v$, giving monomial coordinates $Y_1=y^b,Y_2,\ldots,Y_v$.
On a component $Y_1=\zeta t^{1/g}$ with $\zeta^g=1$. Write the
relative form as
\[
 F(y,z)\,d\log Y_2\wedge\cdots\wedge d\log Y_v
                \wedge d\log z_1\wedge\cdots\wedge d\log z_h.
\]
The wedge is a basis in top degree off the coordinate divisors,
since $d\log t=g\,d\log Y_1$. The only possible poles of $F$
near the centre are along those divisors. Since the chart is
smooth and each $a_i$ is positive, for some $B\ge0$ and
$L\in\Z_{\ge0}^h$ the function
\[
                           A(y,z)=y^{Ba}z^L F(y,z)
\]
is regular on an \'etale neighborhood of the centre.

\begin{lemma}\label{lem:extract}
Let $I(t)$ be the period on this torus divided by $(2\pi i)^n$.
For $0\le\lambda<1$ rational the series
\[
                     \sum_{k\ge0}[t^{k+\lambda}]I(t)\,x^k
\]
is a diagonal of an algebraic series in $v$ variables and of a
rational function in $v+1$ variables over a finite extension of
the field of the chart.
\end{lemma}
\begin{proof}
Expand on small circles. Absolute convergence follows from
regularity after multiplication by the monomial. Integration
keeps precisely the terms of $F$ with $z$-exponent zero and
$y$-exponent $m b$. The change of basis has determinant $\pm1$,
so these contribute $\pm\zeta^m t^{m/g}$ with one orientation
sign. The requested series is zero unless $c=g\lambda$ is integral.
Otherwise its $k$th coefficient is
\begin{equation}\label{eq:ray}
                    \pm\zeta^c[y^{(k+B)a+c b}z^L]A .
\end{equation}
For integer powers even the root-of-unity factor disappears.

Taking a fixed coefficient in one variable preserves algebraicity.
Differentiate, then specialize at zero, first cancelling any common
power of that variable from the coefficients of a polynomial
equation. Differentiation preserves algebraicity by separability.
Taking a section of indices $rk+s$ with $r>0,s\ge0$ also preserves
algebraicity. Filter the desired residue class by roots of unity,
divide by its least monomial and substitute an $r$th root.
Remove any further offset by subtracting the finite initial
polynomial and dividing by a monomial. Both operations preserve
rationality for rational inputs. In the filter use the product
of all rotated denominators, an invariant unit. After division
the numerator and denominator are polynomials in the $r$th power.
The operations preserve regularity at zero. Applying them to
\eqref{eq:ray} gives the algebraic presentation.

For the rational presentation use the local description of an
\'etale morphism \cite[Tag 02GT]{Stacks}. With $X=(y,z)$, after
translation and clearing unit denominators, write
\[
 A=R(X,u(X)),\quad P(X,u(X))=0,\quad u(0)=0,\quad P_u(0,0)\ne0 ,
\]
where $R$ is rational and regular at zero and $P$ is polynomial.
The following version of Furstenberg's residue \cite{Fur,AB}
uses one extra variable. Put
\[
        C(X,s)=R(sX,s)\frac{s P_u(sX,s)}{P(sX,s)}.
\]
Differentiate in the last argument before substitution.
Since $P(sX,s)/s$ has constant term $P_u(0,0)$, this is a rational
Taylor germ. For every multi-index $\beta$,
\begin{equation}\label{eq:extra}
                 [X^\beta]A=[X^\beta s^{|\beta|}]C .
\end{equation}
Indeed the integral of $R(X,s)P_u(X,s)/P(X,s)$ around a small fixed
$s$-circle divided by $2\pi i$ equals $A$ for small $X$, by the
residue at its one enclosed simple root. Expanding first in $X$
computes the constant term after multiplying by $s$. Replacing
$X$ by $sX$ adds $|\beta|$ to the $s$-index.

Take $\beta=((k+B)a+c b,L)$. After extracting the fixed
$z$-coefficients of $C$ we need in each $y_i$ and in $s$ an index
affine in $k$ with positive slope and nonnegative offset. Taking
the sections described above leaves the ordinary diagonal of a
rational input in $v+1$ variables.
\end{proof}

\paragraph{A chart with two sheets.}
Take $t=(y_1y_2)^2$, one deleted divisor $z=0$, and
\[
 F=\frac{1+z}{z\sqrt{1-y_1-y_2}} .
\]
On $y_1y_2=t^{1/2}$ use $y_1,z$ as angular coordinates.
The $z$-integral selects the linear term of $1+z$ and the other
circle selects equal powers of $y_1,y_2$. With
$G=(1-y_1-y_2)^{-1/2}$ the result is
$\sum_{j\ge0}[y_1^jy_2^j]G\,t^{j/2}$. Its integral part starts
$1+105t/64+\cdots$ and is the diagonal of the even sections
of $G$ in both variables. For the rational version put
$P(y,u)=(1-y_1-y_2)(1+u)^2-1$. The root $u=G-1$ is simple
at zero. Formula \eqref{eq:extra} with $R=1+u$ gives
\[
 C(y,s)=\frac{2s(1-s(y_1+y_2))(1+s)^2}
                  {(1-s(y_1+y_2))(1+s)^2-1}.
\]
Cancel $s$ to obtain a unit denominator at the origin. The desired
coefficient is $[y_1^{2k}y_2^{2k}s^{4k}]C$. Taking sections
of strides $2,2,4$ leaves an ordinary three-variable rational
diagonal. Neither the normal circle nor the two sheets cost a
further variable.

\begin{proof}[Proof of the variable assertions of Theorem~\ref{th:main}]
The class of $\gamma$ belongs to $M_0 S$ and $N^{d+1}=0$ on $S$
by \eqref{eq:AB}. Corollary~\ref{cor:lift} gives a cycle
\[
             \widetilde\gamma\in A\cap M_0 H_\C\cap W_d H_\C,
             \qquad \widetilde\gamma-\gamma\in B .
\]
The last membership preserves the entire normalized period.
Proposition~\ref{prop:tori} writes the replacement as a complex
linear combination of local tori with $h\ge n-d$. Thus
\[
                         v=n+1-h\le d+1 .
\]
Choose common determinations on a sector. Project the equality of
periods onto nonnegative integer powers, a linear operation even
when fractional or polar parts cancel. Lemma~\ref{lem:extract}
with $\lambda=0$ gives the upper bounds over $\C$. Pad shorter
inputs by multiplying by $(1-x)^{-1}$ in each unused variable.

When the presentation is over a number field, the centres are isolated intersections defined over algebraic
constants. All equations, roots and chart data and hence the germs
are defined over one finite extension $E/K$. The coefficients of
the linear combination may initially be complex. The equations
for them, one per Taylor coefficient, have entries and right sides
in $E$. A basis of the augmented rows is finite, so consistency
over $\C$ gives a solution over $E$. Apply normalized trace to $K$
to the integrands. It commutes with the diagonal. Sums of conjugates
are rational for rational inputs and algebraic for algebraic ones,
with all denominators still units in the rational case. No extra
variable is used in descent.

The lower bounds in Section~\ref{sec:period} give equality.
Applying the rational bound at any point to the minimum presentation
gives the asserted bound there.
\end{proof}

If a series over $K$ is initially given a rational presentation
only over $\C$, fix its degree bounds and normalize the denominator
to constant term one. The diagonal coefficient conditions are
polynomial equations over $K$. Their ideal is proper and by the
Nullstellensatz has an algebraic point. Trace as above.

\section{Consequences of the variable formula}\label{sec:applications}

\subsection{The case of no logarithms}

\begin{corollary}\label{cor:logfree}
A nonzero rational diagonal is algebraic if and only if its minimal
equation has a logarithm-free local basis at zero. For a series
in $\Q[[t]]$ known to be a rational diagonal, Algorithm~3 of
Bostan, Salvy and Singer \cite{BSS} decides algebraicity
unconditionally from an annihilator and sufficient initial data.
\end{corollary}
\begin{proof}
The equivalence follows from Theorem~\ref{th:main}. Here is a
direct proof which avoids the extraction of local periods. By Corollary~\ref{cor:lift}
the initial period lies in $W_0 S$. Its continuations span $S$
and $W_0$ is flat, so $W_0 S=S$. By \eqref{eq:boundary} the space
$W_0H$ is a quotient of the sum of the degree-zero cohomologies of
the horizontal intersections of codimension $n$. These are finite
families of points over a smaller base. Their monodromy is finite,
hence so is that of $S$. The solutions become single-valued on a
finite cover and extend meromorphically by regular singularity.
They are algebraic by taking symmetric functions of their branches.
Conversely the branches of an algebraic function are finite in
number and span its solution space, so $d=0$.

By \cite[Theorem~12 and Remark~14 in the preprint]{BSS},
the transcendence output is already unconditional. The algebraic
output uses Conjecture~10(3) only to infer algebraicity from the
absence of logarithms at zero for the minimal operator. This is
precisely the implication just proved. The input operator itself
need not be minimal. The promise that the solution is a rational
diagonal is essential to this argument.
\end{proof}

\paragraph{The four-dimensional body-centred cubic lattice.}
In the normalization of \cite[Appendix H.2, (H.13) in the preprint]{HMZ}
the lattice Green function has the presentations
\[
 \D_{x,z,y,u,v}\frac{1}{1-(x+z)(1+y)(1+u)(1+v)}
 =\sum_{j\ge0}\binom{2j}{j}^{\!4}t^j
 =\D_{x_1,\dots,x_4}\prod_{i=1}^4(1-4x_i)^{-1/2}.
\]
Indeed $x^jz^j$ forces the $2j$th geometric term and contributes
one central binomial coefficient. The three remaining variables
supply one each. The right side follows by the binomial theorem.
The diagonal grade is four by \cite[Theorem~3.3 in the preprint]{HK},
applied to the four upper parameters $1/2$ after rescaling the
argument by $256$. Thus $d=3$ by Theorem~\ref{th:main}, and
both displayed presentations are minimal in their respective
classes.

\subsection{Ordinary powers of diagonals}

The logarithmic calculation for powers has a useful general form.
We include the argument because a solution with the largest
logarithm need not be the germ chosen to define the diagonal.

\begin{proposition}\label{prop:power}
For a nonzero rational diagonal $g$ and $a\ge1$,
\[
                        d(g^a)=a\,d(g).
\]
If $d(g)>0$, then $\mu(g^a)= a\,d(g)+2$ and
$\alpha(g^a)= a\,d(g)+1$.
\end{proposition}
\begin{proof}
First, ordinary products are rational diagonals. For inputs $R(X)$
and $S(Z)$ in disjoint lists, use
\[
        \frac{R(X)S(Z)}
        {(1-w\prod_i X_i)(1-w\prod_j Z_j)}.
\]
At common index $n$ the exponents selected from the two geometric
series sum to $n$, leaving complementary diagonal indices.

By Section~\ref{sec:cyclic} some continuation of $g$ must have nonzero coefficient
at logarithmic degree $d(g)$. Its $a$th power has nonzero coefficient
in degree $a\,d(g)$ because meromorphic germs form a field. Every
continuation of $g^a$ is a power of a continuation of $g$, so none
has greater degree. Apply the spanning assertion to $g^a$ and then
Theorem~\ref{th:main}.
\end{proof}

\subsection{The coefficient of the highest logarithm}

Let $b$ be any algebraic point of the sphere and use $s=t-b$,
or $s=1/t$ at infinity. Write $N_b$ for the logarithm of the
unipotent part of the local monodromy on $S$ there. Use a choice
of path for the identification of solution spaces.

\begin{proposition}\label{prop:top}
Let $f$ be as in Theorem~\ref{th:main}. For a solution at $b$ let
$g(s)$ be the coefficient of $(\log s)^d$, possibly zero. For
each rational $0\le\lambda<1$ the series
\[
                     \sum_{k\ge0}[s^{k+\lambda}]g(s)\,x^k
\]
is a rational diagonal over $\C$ in at most $d+2$ variables and
an algebraic-input diagonal in at most $d+1$. If its coefficients
belong to a number field, the bounds hold over that field.
If the minimal equation is irreducible, a nonzero Taylor solution
at $b$ is a rational diagonal exactly when it belongs to $N_b^d S$.
\end{proposition}
\begin{proof}
The simultaneous lift of the initial period lies in $W_d A$.
This space is globally invariant, so it maps onto $S$.
Take a lift $x\in W_d A$ of the solution in the statement.
Repeat the compactification at $b$ with local parameter $s$.
The calculation of Proposition~\ref{prop:tori} gives
$W_d H\subset M_{2d}^{(b)}H$, since each grade of weight $q\le d$
has limit indices at most $2q$. Thus $N_b^d x$ lies in
$M_0^{(b)}H\cap W_d H$, using the same notation for the ambient
logarithm. After taking a loop power killing the finite part,
continuation translates $\log s$ by $2\pi i$ times that power.
Taking its logarithm and dividing by the power shows that $N_b$
acts on the expansion as $2\pi i\,\dd_{\log s}$. The period of
$N_b^d x$ is therefore $(2\pi i)^d d!\,g(s)$. Apply
Proposition~\ref{prop:tori}, Lemma~\ref{lem:extract} and the
linear descent argument. The same reasoning applies to any
Taylor element of $N_b^d S$ by taking $\lambda=0$.

For the converse, irreducibility of the operator implies
irreducibility of the solution representation. Indeed a proper
invariant span gives a rational Wronskian equation as in
Section~\ref{sec:cyclic}, and right division by that equation has
zero remainder by the dimension of its kernel. Thus just one
original weight $w$ occurs on $S$. We have $w\le d$ and, at zero,
$M_{-1} S=0$. The relative isomorphisms \eqref{eq:relative} bound
the limit indices by $2w$, so $N^{w+1}=0$ and $w=d$.
Consequently $M_0 S=N^d S$ at zero.

If a nonzero Taylor solution at $b$ is a rational diagonal,
its minimal operator is the given one in the local coordinate,
by irreducibility. Apply the preceding paragraph to this new
presentation. Its largest logarithmic degree at $b$ is $d$,
since each of the two base points realizes the global maximum
by Theorem~\ref{th:main}. Its initial torus puts this solution
in $M_0 S=N_b^d S$ for that presentation. The last space depends
only on the local operator. For an algebraic solution the assertion
also follows directly from $d=0$.
\end{proof}

\subsection{Changing the parameter}

Let $A$ be a nonconstant algebraic Puiseux germ of positive order,
and suppose $f(A(t))$ is Taylor. Then it is a rational diagonal
and has the same maximum logarithmic degree as $f$. To see the
first assertion clear ramification by $t=s^e$. In a rational
presentation $R$ replace $x_0$ by $x_0 A(s^e)/s$, taking
$s=\prod x_i$. This is an algebraic Taylor germ. Only equal
indices in $R$ survive diagonal extraction, so its diagonal is
$f(A(s^e))$. Apply the algebraic-to-rational conversion of
\cite[Lemma~3.2 in the preprint]{HK} and take the section of
multiples of $e$ in every variable. For the block bound the
finite covering argument of Section~\ref{sec:period} gives
$d(f\circ A)\le d(f)$, since the original local monodromy is
raised to a positive power under pullback. Apply the same bound
to a local algebraic Puiseux inverse to get equality.
These arguments apply over algebraic constants, or over $\C$.
Rationality itself can change under an algebraic substitution.

\subsection{Finding a minimum presentation}

\begin{corollary}\label{cor:algorithm}
Given a rational Taylor presentation over $\Q$, there is a
terminating procedure returning one in the minimum number of
variables over $\Q$.
\end{corollary}
\begin{proof}
We describe two searches. Neither requires a decision that a
numerically evaluated period is zero.

First we can obtain an annihilator of any candidate diagonal.
The affine fibre of Section~\ref{sec:cyclic} is an open torus
with the denominator inverted, over $\Q(t)$. With $x_0$ eliminated,
differentiate at fixed $x_1,\ldots,x_n$. Enumerate rational
linear differential operators $L\ne0$ and regular relative
$(n-1)$-forms $\beta$ on this affine fibre until
$L\omega=d_{\rm rel}\beta$. This is a rational identity.
Finite-dimensionality of de Rham cohomology and the computation
by global forms on an affine variety give termination. In one
variable use a rational annihilator directly, including for zero.

Enumerate rational presentations in at most the initial number of
variables. Equality with the given diagonal is decidable. Find
a common left multiple of their annihilators by linear dependence
of successive derivative rows in the direct sum of the two systems.
After clearing denominators and removing the lowest power of $t$,
write it as $\sum_{i\ge0}t^i P_i(\theta)$ with
$\theta=t\dd_t$ and $P_0\ne0$. A nonzero Taylor solution starting
at degree $m$ requires $P_0(m)=0$. Hence comparison through the
largest nonnegative integer root suffices, with no comparisons
needed if none exists. Keep the smallest verified upper bound.

For lower bounds use a regular singular annihilator $L$ of the
given series with rational exponents. For a monic operator of order $l$ the search can require
at each finite pole and in the coordinate at infinity that the
coefficient of the $i$th derivative have pole order at most $l-i$
and that all roots of the indicial polynomial be rational.
These are finite tests over algebraic numbers. They hold for the least dependence of the cohomology
class, by regular singularity and quasi-unipotence of its cyclic
module. If the series is zero the equality test with zero suffices.
Choose $e$ clearing the local exponents at zero. At a small rational
ordinary base point, let $T$ be a positive circuit of zero and
enumerate rational polygonal loops $\sigma$ avoiding the singularities.
Search in parallel for nonzero jets of length $\ord L$ of
\[
        \sigma f-f,\qquad (T^e-I)^j\sigma f
                          \quad (1\le j<\ord L).
\]
The first gives lower bound two and the others give $j+2$.
They only concern the continuation span of $f$, even if $L$
has extra solutions.

Nonvanishing is recognizable to increasing certified precision.
A small rational polydisc where the sum of the absolute nonconstant
terms in the denominator is smaller than its constant term in
absolute value gives geometric bounds on the initial series and
its derivatives by Cauchy's estimate. For transport on a segment
of length $l$ with companion matrix norm at most $C$, the term
of order $r$ in the iterated integral expansion is bounded by
$(Cl)^r/r!$. Subdivision gives rational bounds on the matrix and
its derivatives away from poles, hence effective Riemann sum
errors for any finite truncation. A disc excluding zero certifies
a nonzero coordinate.

Every required homotopy class has a polygonal representative of
this kind. A nonrational series has a continuation different from
itself, since a single-valued regular singular solution is meromorphic
on the sphere. For $d>0$ the spanning argument supplies a witness
at $j=d$. Start at lower bound one and interleave all searches,
including all precisions. By Theorem~\ref{th:main} the bounds
eventually coincide. No running-time bound is asserted.
\end{proof}

\section{Logarithms and curvature modulo primes}\label{sec:arith}

Let $\nabla$ be the connection of a system over $K(t)$, where $K$
is a number field. For a reduction in characteristic $p$ and
a derivation $D$ put
\[
               \psi(D)=\nabla_D^p-\nabla_{D^p}.
\]
In the second term $D^p$ is again a derivation. The product rule
makes the difference linear over the function field. We take the
index of a nilpotent endomorphism to be the least positive exponent
that kills it. All reductions below are at the generic point of the
line, after removing finitely many finite places. We first isolate
the lower bound, in the spirit of the residue argument in
Katz \cite[\S13]{Katz}.

\begin{proposition}\label{prop:lower}
Suppose a system over $K(t)$ is regular singular at zero with
quasi-unipotent monodromy there. If its largest block has length
$d+1$, then $\psi(\dd_t)^d\ne0$ at every sufficiently large residue
characteristic.
\end{proposition}
\begin{proof}
Write $t=z^e$ so that the local monodromy becomes unipotent.
In a local frame for $\delta=z\dd_z$ we want a regular connection
matrix with nilpotent constant term $R$ satisfying $R^d\ne0$.
We explain why such a frame may be taken rational over a number
field, before reducing.

Take a local fundamental matrix $F$ of horizontal columns after
base change. Write its monodromy on the right as $\exp(2\pi i L)$
with $L$ nilpotent. Then $G=F\exp(-L\log z)$ is single-valued
and meromorphic at zero by regular singularity. The same holds
for its inverse. In the frame $G$ the horizontal columns are
$z^L$, so the connection matrix is $-L$. Replace $G$ by a sufficiently
long Laurent truncation $G_0$. Indeed $G^{-1}G_0=I+O(z)$ once
the truncation order exceeds the pole order of $G^{-1}$. This
extra change of frame leaves the residue unchanged.

The finitely many coefficients of $G_0$ can be chosen algebraic.
Fix its exponent range and the order of its determinant. In the
change-of-frame formula $G_0^{-1}(\delta G_0+M G_0)$, where $M$
is the original connection matrix, regularity and the prescribed
conditions $R^{d+1}=0$, $R^d\ne0$ are finitely many polynomial
conditions and inequations over $\overline{\Q}$. This follows by
using the adjugate and the first nonzero determinant coefficient.
A complex solution gives an algebraic one. Explicitly, invert
the finitely many required nonzero quantities, take a transcendence
basis for the field generated by the entries, and express these
generators and inverses in a power basis of a finite separable
extension. Specialize the parameters away from the finitely many
denominators in those expressions and in the monic equation of
the primitive element. Sending that element to any root preserves
the relations by monic division.

For large $p$ the resulting lattice still exists and a chosen
nonzero entry of $R^d$ remains nonzero. Since $\delta^p=\delta$
and $\delta$ kills constants on the residue fibre, the curvature
induces
\[
                          R^p-R=-R
\]
there. Its $d$th power is thus nonzero already on the generic fibre.

For completeness, with $\theta=t\dd_t$ one has
$\psi(\theta)=t^p\psi(\dd_t)$. Commute coefficients to the left
in $(t\nabla_{\dd_t})^p-t\nabla_{\dd_t}$. Its leading term is
$t^p\nabla_{\dd_t}^p$. The lower coefficients are universal by
the product rule and vanish by applying the scalar identity
$\theta^p-\theta=0$ to $1,t,\ldots,t^{p-1}$ successively.
Here $\dd_t^p=0$ on the rational field. The pullback satisfies
$\delta=e\theta$ on base functions and its curvature matrix in
the pulled-back frame is $e^p\psi(\theta)$, by applying the
iterates to the original basis. Since $p\nmid e$, neither the
scalar nor the separable extension changes the index.
\end{proof}

\subsection{The upper bound from the minimum presentation}

\begin{proof}[Proof of the curvature assertion of Theorem~\ref{th:main}]
By Proposition~\ref{prop:lower} it suffices to prove
$\psi(\dd_t)^{d+1}=0$. Use a rational presentation in $n+1$
variables with $n=d+1$. Compactify the open torus fibre to a
smooth projective pair $(Z,D)$ over the function field after a
finite extension if necessary. Since the boundary is simple
normal crossings, logarithmic de Rham cohomology computes the
cohomology of the complement in characteristic zero with its
Gauss--Manin connection.

Here one may apply Katz's logarithmic global nilpotence theorem
\cite[Theorem~10.0, logarithmic version]{Katz}. The number of
nonzero logarithmic Hodge groups in total degree $n$ is at most
$n$ by rationality of the compactification, exactly as in
Section~\ref{sec:period}. We give a direct filtration argument to
exhibit the missing step.

Consider the quotient of relative complexes
\[
             \mathcal C^\bullet=
             \Omega_Z^\bullet(\log D)/\Omega_Z^\bullet.
\]
Its degree-zero term vanishes. The natural map
\begin{equation}\label{eq:inj}
 H^n_{\rm dR}(X_t)\longrightarrow \mathbb H^n(Z,\mathcal C^\bullet)
\end{equation}
is injective. Indeed the kernel is the image of $H^n_{\rm dR}(Z)$.
Writing $T=(\C^*)^n$ and $Y=T\setminus X_t$, the sequence
\[
        H_c^{n-1}(Y)\longrightarrow H_c^n(X_t)
                         \longrightarrow H_c^n(T)
\]
shows that $H_c^n(X_t)$ has weights at most $n-1$. Compactly
supported cohomology in degree $n-1$ has this bound, and $H_c^n(T)$
has weight zero by the one-dimensional computation and K\"unneth.
Duality puts all weights of $H^n(X_t)$ at least at $n+1$.
The pure weight $n$ of the proper source forces zero image.
De Rham comparison proves \eqref{eq:inj}. The map is horizontal,
since the quotient is compatible with filtering absolute forms
by base degree.

These are finite-dimensional statements over a number field
function field. For clarity, spread the smooth proper pair over
an open subset of the base over localized integers. The relative logarithmic and ordinary
forms and their quotients are flat over a smaller base. For the
quotients this follows also from the coordinate monomial description
of the inclusions. Proper coherent cohomology and generic freeness
give base change for the cohomology of each term after shrinking.
Apply generic freeness also to the kernels and images on the
finitely many pages of the relative hypercohomology spectral
sequences and to their comparison maps. These constructions are
linear over the base. They preserve the injection between the two
proper complexes' cohomology spaces at the generic points of
the remaining residue curves.

The connection itself satisfies a Leibniz rule. Its compatibility
with reduction follows instead from the cochain formula below,
which uses only local lifts, differentiation and contraction,
all defined over the same localization after shrinking. The formula
works before as well as after passage to the quotient complex.
There is no appeal to logarithmic comparison with the
open fibre in characteristic $p$.

The scalar differential module is a subquotient of the source
of \eqref{eq:inj}, up to duality. Indeed the least relation on
$[\omega]$ annihilates $f$ under integration. Division on the
right by the monic minimal operator of $f$ gives zero remainder
by minimality. Thus the cyclic quotient and its maps are defined
algebraically, regardless of the field of definition of the period
kernel in \eqref{eq:AB}. Finitely many matrix identities and
nonzero minors preserve this subquotient and \eqref{eq:inj}
at the generic point of every remaining residue curve.

We explain why curvature raises the \v{C}ech filtration on the
quotient complex. Choose a finite affine cover by relative
coordinate charts, and lifts $V_i$ of $\dd_t$ tangent to every
component of $D$. Such lifts are obtained by holding the relative
coordinates fixed. On an intersection indexed by $i_0,\ldots,i_a$,
lift a relative form to an absolute one by requiring contraction
with $V_{i_0}$ to vanish. This splits projection to relative
forms, since $dt(V_{i_0})=1$. It respects ordinary and logarithmic
forms and so works on their quotient.

In the connecting map for the base-degree sequence the component
preserving \v{C}ech degree is the Lie derivative
$\mathcal L_{V_{i_0}}$. Indeed contract the differential of this
lift with $V_{i_0}$ and use Cartan's identity. In the \v{C}ech
differential only the face dropping the first index changes
the splitting. It contributes contraction by a difference of lifts,
with the total-complex sign, and raises \v{C}ech degree by one.
In particular the connection preserves the decreasing filtration
by \v{C}ech degree, and on its first page, taking form cohomology
on each intersection, it acts by the indicated Lie derivative.
Affine intersections suffice since the terms are quasi-coherent.

In characteristic $p$, $\mathcal L_V^p=\mathcal L_{V^p}$.
Both sides are derivations and agree on functions and their
differentials, hence on logarithmic forms by localization.
The field $V^p$ is tangent to the boundary and vertical since
$\dd_t^p=0$. Its Lie derivative is homotopic to zero by contraction,
which preserves the quotient for a tangent vertical field.
Thus curvature vanishes on the first page and hence on every
associated grade of the abutment. Each application moves at least
one column. In total degree $n$ only columns $0,\ldots,n-1$ occur,
because the relative form degrees start at one. Therefore
$\psi(\dd_t)^n=0$ on the target of \eqref{eq:inj}. This bound
passes to subquotients and duals. Together with the nonvanishing
of the preceding power it gives exactly the asserted index.
\end{proof}

For a transcendental diagonal $d\ge1$, so the curvature is
nonzero at every sufficiently large prime. The index formula
specifies the first power that vanishes at all these primes.

\section{The two unipotent directions}\label{sec:ell}

The coefficient of $y^0$ in $(1+y)^{2n}/y^n$ is $\binom{2n}{n}$.
Expanding the inverse square root gives the second binomial factor.
Thus
\begin{equation}\label{eq:ct}
       E(t)=\CT_y\left(1-\frac{t(1+y)^2}{4y}\right)^{-1/2}.
\end{equation}
Here one expands first in $t$ and then takes the constant Laurent
coefficient of each term. On setting $t=xy$, this is also the
two-variable algebraic diagonal of $(1-x(1+y)^2/4)^{-1/2}$.

Let $\theta=t\,d/dt$. The ratio of consecutive coefficients of
\eqref{eq:E} gives
\begin{equation}\label{eq:leg}
 \theta^2 v=t(\theta+1/2)^2v,\qquad
 t(1-t)v''+(1-2t)v'-v/4=0 .
\end{equation}
The second expression is invariant under $t\mapsto1-t$. The
Wronskian of two solutions is a constant times $1/(t(1-t))$.
Consequently the solution plane $V$ has an invariant determinant
pairing.

\begin{lemma}\label{lem:dense}
The monodromy of $V$ is Zariski dense in $\SL(V)$, even after
restriction to any subgroup of finite index. The local monodromies
at zero and one are nonidentity unipotents with distinct fixed lines.
\end{lemma}
\begin{proof}
Reduction of order gives a second solution at zero,
\[
          E(t)\int^t\frac{du}{u(1-u)E(u)^2}.
\]
The integrand has residue one. A circuit adds $2\pi i E$ to this
solution. At one the fixed line is spanned by $E(1-t)$ by symmetry.
To see that these lines differ, let $c_n=[t^n]E$. Then
\[
             \frac{(n+1)c_{n+1}}{nc_n}
                 =1+\frac{1}{4n(n+1)}\quad(n\ge1).
\]
It follows that $E$ is unbounded as $t$ increases to one along the
real interval, whereas $E(1-t)$ tends to one.

Choose the two fixed lines as coordinate axes. Powers of the two
loops give upper and lower triangular shears, respectively. Any
finite-index subgroup contains a positive power of each loop.
A polynomial vanishing at infinitely many parameters of a shear
vanishes identically, so both full shear groups lie in the closure.
They generate $\SL_2$ by row reduction.
\end{proof}

We shall use the following elementary consequence. On the space
$\Sym^q V$ of binary forms of degree $q$ the linear span of the
matrices of any such subgroup is the full endomorphism algebra.
Indeed this span is a closed algebra, so it contains the diagonal
torus and both shear groups. The diagonal weights $q,q-2,\ldots,-q$
are distinct. Interpolation gives the projection onto each monomial.
Sandwiching a shear between two projections gives a nonzero multiple
of the corresponding matrix unit, using the other shear if necessary.
In particular $\Sym^q V$ is irreducible. The logarithm of a nontrivial
shear acts, up to a nonzero factor, as $X\dd_Y$. The monomials
$Y^q,XY^{q-1},\ldots,X^q$ form one chain.

\section{Multiplying by an algebraic function}\label{sec:prod}

We first identify the solutions of the product equation. This step
distinguishes the number of branches of an algebraic function from
the dimension of their span.

\begin{proposition}\label{prop:space}
Let $U$ be the complex span of the analytic continuations of $h$.
The solution space of the minimal equation of $hE^q$ is the image
under multiplication of
\[
                          U\otimes\Sym^q V .
\]
Multiplication is injective, and the monodromy on the tensor product
is the action of the same loop on both factors. If $U$ is irreducible
then the scalar equation is irreducible.
\end{proposition}
\begin{proof}
Work on the sphere with the singularities of both factors deleted,
and choose compatible germs at a base point. Deleting extra points
does not decrease either image, since paths can be moved off finitely
many points. The kernel of the action on $U$ has finite index.
By Lemma~\ref{lem:dense} the algebra of its action contains
$I\otimes\operatorname{End}(\Sym^q V)$.

The kernel of multiplication is invariant under this algebra.
Applying the matrix units to a nonzero element of the kernel would
give $u\otimes E^q$ in the kernel for some $u\ne0$. This is impossible
in the field of meromorphic germs. The same units applied to
$h\otimes E^q$ show that its orbit spans $h\otimes\Sym^q V$ and then,
by continuation, the full tensor product. More generally every
invariant subspace has the form $U'\otimes\Sym^q V$ with $U'$ invariant
under the finite group on $U$. This proves the irreducibility assertion
once we identify the equation, since a proper right factor would
give a proper invariant solution space.

For the order upper bound, take a basis $h_1,\ldots,h_b$ of branches.
Their Wronskian is nonzero. Indeed by constant row operations one can
arrange distinct vanishing orders at an ordinary point, and the
leading determinant is a Vandermonde determinant in those orders.
The monic equation of order $b$ given by adjoining one column to
the Wronskian has single-valued algebraic coefficients. Such
coefficients are rational, since a single-valued algebraic germ
has at worst a pole at each excluded point. This follows at once
from the root bound for a monic polynomial with meromorphic
coefficients.

Write both equations as first-order systems on columns of derivatives.
Taking the symmetric power of the Legendre system and tensoring with
the algebraic system gives a rational system of rank $b(q+1)$.
The product is a coordinate. Successive derivatives of that coordinate
are rational rows applied to the system, so the first $b(q+1)+1$
rows are dependent. Conversely every continuation solves the same
scalar equation. The orbit dimension just proved gives the matching
lower bound on its order.
\end{proof}

At zero the finite factor is diagonalizable. Taking a positive power
of the loop kills this factor and leaves $b$ copies of a single
chain of length $q+1$. A positive power does not change the block
lengths of a unipotent matrix, since its logarithm is multiplied by
a nonzero integer. This proves $d(hE^q)=q$. The blocks just counted belong to the
unipotent part. The finite factor can contribute nontrivial
eigenvalues when $h$ is arbitrary.

In fact, if $G_h$ denotes the continuation group on $U$, the
joint Zariski closure on $U$ and $V$ is $G_h\times\SL(V)$.
The kernel on $U$ is dense in the second factor by
Lemma~\ref{lem:dense}. Translating that factor by one representative
for each element of $G_h$ gives the whole product. Its action on
the product germs is the tensor action, which can have a central
kernel.

\section{One residue for all the square roots}\label{sec:bounds}

Put $Y=y_1\cdots y_q$, $T=xY$ and
\begin{equation}\label{eq:eta}
 L_i=1-\frac{x}{4}\prod_{j\ne i}y_j\,(1+y_i)^2,\qquad
                         \eta=\prod_{i=1}^q L_i .
\end{equation}
We choose the square root with value one. After substituting
$x=t/Y$, the $i$th factor depends on $t$ and $y_i$ alone. Thus
\begin{equation}\label{eq:alg}
              \D\frac{h(T)}{\sqrt\eta}=h(t)E(t)^q .
\end{equation}
Indeed $x^n y_1^{a_1}\cdots y_q^{a_q}$ becomes $t^n\prod y_i^{a_i-n}$.
The constant terms now separate by \eqref{eq:ct}. This proves the
algebraic upper bound over $K$.

\subsection{A simple root}

The following version of Furstenberg's residue construction
\cite{Fur} explains why only one extra variable is needed. We write
$\mathbf y=(y_1,\ldots,y_q)$. For the simple-root formula
in one variable and the problem of multiple roots see Adamczewski
and Bell \cite[\S3 of the preprint]{AB}.

\begin{lemma}\label{lem:res}
Let $P(x,\mathbf y,r)$ be a polynomial with $P(0,\mathbf y,a)=0$
identically and $P_r(0,\mathbf0,a)\ne0$. Let $R$ be the root with
$R(0,\mathbf y)=a$. For any polynomial $C$ one has
\begin{equation}\label{eq:res}
 \D_{s,x,\mathbf y}
 \frac{s C(sx,\mathbf y,a+s)}{P(sx,\mathbf y,a+s)}
    =\D_{x,\mathbf y}\frac{C(x,\mathbf y,R)}{P_r(x,\mathbf y,R)} .
\end{equation}
After cancellation of $s$ the input on the left is regular at the
origin.
\end{lemma}
\begin{proof}
Factor $P(x,\mathbf y,a+s)=(s-\rho)D(x,\mathbf y,s)$ with
$\rho=R-a$ divisible by $x$ and $D$ a unit. Existence and uniqueness
of the root follow by successively comparing powers of $x$, dividing
by $P_r(0,\mathbf y,a)$ each time. Expand
\[
 \frac{s}{s-\rho}=\sum_{\ell\ge0}\rho^\ell s^{-\ell}.
\]
At each $x$-degree only finitely many negative powers occur. The
constant term in $s$ of $sC/P$ is therefore $C/D$ evaluated at
$s=\rho$, giving the right-hand integrand. Replacing $x$ by $sx$
adds $n$ to the $s$-degree at $x$-degree $n$. This converts the
constant term to the desired diagonal. The factor $s$ divides the
new denominator and the quotient has constant term $P_r(0,\mathbf0,a)$.
\end{proof}

\subsection{Separating the two signs}

We give the details for arbitrary $h$, since a polynomial equation
for $h$ can have a multiple root at the origin. There are a polynomial
$A$, an integer $l\ge1$ and a power series $H$ such that
\[
 h(t)=A(t)+t^l H(t),\qquad F(t,H(t))=0,\qquad F_Z(0,H(0))\ne0
\]
for some $F\in K[t,Z]$. To see this, take a separable equation
$G(t,h)=0$, set $a=\ord_t G_Z(t,h)$ and choose $l>a$. Truncate
$h$ just before degree $l$ to get $A$. In $G(t,A+t^l Z)$ the linear
coefficient has order $a+l$ and the higher coefficients have order
at least $2l$. Substitution of $H$ shows that the constant coefficient
has order at least $a+l$. Division by $t^{a+l}$ gives $F$.

Choose $c\in K$ so that $H(0)+c\ne0$ and
$F(0,-H(0)-2c)\ne0$. Only finitely many choices are excluded. Put
\[
 P=F(T,\sqrt\eta\,r-c)F(T,-\sqrt\eta\,r-c).
\]
This is a polynomial, being even in $\sqrt\eta$. The root
$R=(H(T)+c)/\sqrt\eta$ specializes at $x=0$ to the constant $H(0)+c$
and is simple there at $\mathbf y=\mathbf0$. Taking $C=rP_r$ in
Lemma~\ref{lem:res} gives the diagonal of $R$. Multiplying $C$ by
$T^l$ gives the diagonal of $T^l R$. Applying the lemma once more
with polynomial $\eta r^2-1$ and numerator
$(A(T)-cT^l)r(2\eta r)$ supplies the missing term. The two rational
inputs can be added in the same variables. This proves
$\mu(hE^q)\le q+2$ without any extension of $K$. As a check,
setting $q=0$, $Y=1$ and $\eta=1$ in the residue construction gives
two rational variables for an algebraic series. For a nonrational
algebraic series this is minimal, and finite monodromy gives $d=0$.
A rational series needs only one variable.

The counts follow either from Theorem~\ref{th:main} or directly
from the block length in Proposition~\ref{prop:space} and the two
lower bounds in Section~\ref{sec:period}.

\subsection{The three-variable minimum by residues}
\begin{lemma}\label{lem:two}
A rational diagonal in two variables is algebraic.
\end{lemma}
\begin{proof}
On a small fixed circle integrate $R(t/y,y)\,dy/y$ and divide by
$2\pi i$. For small $t$ this extracts the diagonal. At a generic
such $t$ the enclosed poles are among finitely many algebraic
functions of $t$. Their residues are algebraic, also at multiple
poles by differentiation. In a neighborhood avoiding collisions
and crossings of the circle the sum is a fixed sum of these germs.
Its polynomial equation holds for the diagonal by continuation.
\end{proof}

For $q=1$ the logarithm in Lemma~\ref{lem:dense} already excludes
algebraicity. Indeed a finite orbit of branches would give finite
monodromy on their span. Lemma~\ref{lem:two} now proves the rational
lower bound three, and the algebraic lower bound two is immediate.

\section{What a Jordan block says about the sign}\label{sec:forms}

Let $B$ be a nondegenerate invariant bilinear form on a complex
representation $W$, with $B(y,x)=\epsilon B(x,y)$,
$\epsilon\in\{1,-1\}$. We recall the linear algebra behind the
classical parity rule for nilpotent orbits in the orthogonal and
symplectic Lie algebras, recorded for example in
\cite[\S5.2 of the preprint]{COT}.

\begin{lemma}\label{lem:parity}
If a block length $j$ of the unipotent part of a group element
occurs with odd multiplicity, then $\epsilon=(-1)^{j-1}$.
\end{lemma}
\begin{proof}
The unipotent part is an isometry. Indeed taking the adjoint sends
the group element to its inverse, so uniqueness of the commuting
semisimple and unipotent factors gives the same identity for the
unipotent part. Write the latter as $\exp N$. Invariance under
$\exp(zN)$ holds for integer $z$ and hence for all $z$ by polynomial
continuation. Differentiation gives $N^*=-N$.

A block of length $j$ contributes its top vector to
\[
       P_j=\ker N^j/(\ker N^{j-1}+N\ker N^{j+1}).
\]
Shorter blocks are killed by the first summand in the denominator
and longer ones by the second. On $\ker N^j$ consider
$B(x,N^{j-1}y)$. Its radical consists of those $x$ with
\[
     N^{j-1}x\in(\ker N^j)^\perp=\im N^j .
\]
If $N^{j-1}x=N^j w$, then $N^{j+1}w=0$ and
$x-Nw\in\ker N^{j-1}$. The converse is immediate. Thus the induced
form on $P_j$ is nondegenerate of sign $\epsilon(-1)^{j-1}$.
In odd dimension it must be symmetric.
\end{proof}

For a single chain of length $q+1$ this gives the sign $(-1)^q$.
One can see the form on $\Sym^q V$ directly. Restrict the product of
$q$ determinant pairings on $V^{\otimes q}$ to symmetric tensors.
It pairs $X^q$ with $Y^q$ nontrivially. Its radical is invariant,
hence zero by irreducibility. Its sign is $(-1)^q$.

To reverse the sign, tensor with a second plane carrying a determinant
pairing. We want this plane to have finite monodromy, so that it
does not lengthen the chain, and to be irreducible, so that neither
copy can be removed from the equation. The quaternion group supplies
both properties.

\section{An algebraic factor with two independent branches}\label{sec:quaternion}

Fix an integer $k\ge1$. Set
\begin{equation}\label{eq:zu}
       z=t^{4k}(1+t),\qquad u=(1+t)(1-z),\qquad v=\sqrt{1-z}.
\end{equation}
At the origin take $v(0)=1$ and define
\[
   A=u^{1/4}\sqrt{(1+v)/2},\qquad
   C=u^{1/4}\frac{t^{2k}\sqrt{1+t}}{2\sqrt{(1+v)/2}},
\]
with the remaining roots normalized to value one. Thus $A(0)=1$,
$C$ has order $2k$, and $C^2=u^{1/2}(1-v)/2$. In particular,
\[
      A^4+C^4=u(1-z/2),\qquad A^4C^4=u^2z^2/16 .
\]
Consider
\begin{equation}\label{eq:p}
 p(t,r)=(r^4-A^4)(r^4-C^4)
       =r^8-u(1-z/2)r^4+u^2z^2/16 .
\end{equation}
The algebraic multiplier we use is
\begin{equation}\label{eq:B}
 B_k(t)=\frac{4}{p_r(t,A)}
       =\frac{1}{A^3(A^4-C^4)} .
\end{equation}
It is a rational-coefficient Taylor series with constant term one.
The derivative in this expression will remove the numerator of the
residue in Lemma~\ref{lem:res}.

\begin{lemma}\label{lem:quat}
The splitting field of $p$ over $\C(t)$ has degree eight. Its
group acts on the span of $A,C$ as the quaternion group $Q_8$
in $\SL_2(\C)$. The span of the branches of $B_k$ is an isomorphic
plane. Both planes have trivial local monodromy at zero.
\end{lemma}
\begin{proof}
First work on the $z$-sphere. On the interval $0<z<1$ choose the
positive branches of
\[
  (z(1-z))^{1/4}
   \left(\sqrt{\frac{1+\sqrt{1-z}}2},
         \sqrt{\frac{1-\sqrt{1-z}}2}\right).
\]
Around zero the first inner coordinate is a unit and the second
is a unit times $\sqrt z$. Around one they exchange without a
sign, as both are close to the same positive number there.
The common prefactor acquires $i$ around either point. The two
matrices on the column of functions are
\[
        I_1=i\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
        I_2=i\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
These loops generate the fundamental group off $0,1,\infty$.
The matrices square to $-I$ and anticommute. Their group has
eight elements, each of determinant one. It has no invariant line
since the second matrix exchanges the two eigenlines of the first.

Pull back by $z=t^{4k}(1+t)$. Delete the extra branch values and
their inverse images. The covering is connected of degree $4k+1$,
so the subgroup of loops that lift to closed loops on a fixed sheet
has that index. Under the surjection to $Q_8$ the index of its
image divides $4k+1$, by adjoining the kernel to the subgroup.
It also divides eight. Thus the full group survives. Dividing both
coordinates by $t^k$ gives $A,C$ and leaves the matrices unchanged.

The orbit of $A$ consists of the eight distinct functions
$\zeta A,\zeta C$ with $\zeta^4=1$. They are all roots of
\eqref{eq:p}. The field they generate is the splitting field.
Its continuation subgroup fixes only rational functions by the
single-valued algebraic function argument in
Proposition~\ref{prop:space}. Hence it is the full Galois group.

Finally $4/p_r(t,\zeta r)=\zeta\,4/p_r(t,r)$ for $\zeta^4=1$.
Replacing $A,C$ by $4/p_r(t,A),4/p_r(t,C)$ gives the same signed
permutations with scalar factors. These two functions are independent,
since the second has order $-6k$ at zero and the first has order
zero. All these expansions have integral powers of $t$.
\end{proof}

\subsection{The differential equation and its form}

Proposition~\ref{prop:space} gives irreducibility and the orders in
Theorem~\ref{th:sign}. The algebraic plane $U$ of
Lemma~\ref{lem:quat} has an invariant alternating determinant
pairing. Consequently $U\otimes\Sym^q V$ carries a nondegenerate
pairing of sign $(-1)^{q+1}$. On either row the determinant character
is trivial, since both generators of the finite group have determinant
one and $\Sym^q$ takes a shear to a unipotent matrix. The formula
$\det(S\otimes T)=(\det S)^{\dim T}(\det T)^{\dim S}$ gives the
tensor assertion.

In fact the effect of an arbitrary algebraic factor on the symmetry
has a simple description.

\begin{proposition}\label{prop:sign}
Suppose the branch span $U$ of $h$ is irreducible. The equation
of $hE^q$ is self-dual exactly when $U$ is self-dual as a finite
group representation. In this case its sign is $(-1)^q$ times
the sign on $U$.
\end{proposition}
\begin{proof}
First work with continuation. In a basis of $U$ the blocks of an
invariant pairing must be invariant under the copy of $\SL(V)$
in the joint closure. On $\Sym^q V$ every such block is a scalar
multiple of the determinant pairing of Section~\ref{sec:forms}.
Indeed composing with the inverse of that pairing gives an
endomorphism commuting with all matrix units. The matrix of these
scalars is exactly a pairing on $U$, invariant under $G_h$ and
nondegenerate precisely when the original form is. Conversely a
pairing on $U$ gives the tensor pairing. For an irreducible $U$ an
invariant nondegenerate pairing is unique up to scalar by the
eigenspace argument, so transposition gives either sign.

We check that these forms are invariant under
the differential Galois group itself. Let $\mathcal Y$ be a
fundamental matrix of the scalar companion system, with columns of
successive derivatives, and $J$ the matrix of the monodromy pairing
on constants. The entries of $\mathcal Y^{-{\rm t}}J\mathcal Y^{-1}$
are single-valued. In the two cases of Theorem~\ref{th:sign} the
same holds for $\det\mathcal Y$. At each singular point these
functions are rational in a
local logarithm over meromorphic germs after a finite covering, by
\eqref{eq:leg} and algebraicity of the other factor. Here
\eqref{eq:leg} is regular singular also at infinity, as follows by
putting $t=1/z$ in its Euler form, with repeated exponent $1/2$.
The translation argument in Section~\ref{sec:cyclic} makes the
entries rational in $t$. A differential automorphism fixes
them and acts by $\mathcal Y\mapsto\mathcal Y M$ with $M$ constant,
so $M^{\rm t}JM=J$, and in the two stated cases $\det M=1$. The rational matrix of the
pairing gives the isomorphism to the dual system by differentiation.

Conversely an invariant form for the differential Galois group is
invariant under continuation, which acts by differential
automorphisms on the field of solution germs. Any two such pairings,
using the first to identify the space with its dual, give a commuting
endomorphism. An eigenspace is invariant, so irreducibility makes
this endomorphism scalar. In particular the opposite sign cannot occur.
\end{proof}

\subsection{Distinguishing the examples}

The $4k+1$ roots of $t^{4k}(1+t)=1$ are distinct. The only nonzero
finite critical point is $-4k/(4k+1)$, where the value lies strictly
between zero and one. None of the roots is $0$ or $1$. At each of
them the algebraic plane has local monodromy conjugate to $I_2$,
of order four, and the Legendre plane is ordinary. The tensor
therefore has order-four monodromy there as well.

In fact the number of points of nontrivial monodromy in the second
row is exactly $4k+5$. The only other candidates are $-1,0,1,\infty$.
At $-1$ the map to zero is unramified and gives $I_1$ up to conjugacy.
At zero and one there is a nontrivial unipotent part. At infinity
substituting $t=1/z$ and $v=z^{1/2}w(z)$ into \eqref{eq:leg} gives
the same Legendre equation for $w$. Its nontrivial unipotent part
survives the symmetric power and tensoring by a finite representation.
A M\"obius change preserves this count, so distinct positive values of $k$
give inequivalent examples.

\section{Reciprocals with irreducible denominators}\label{sec:poly}

We now exhibit the rational functions promised in Theorem~\ref{th:sign}.
With the notation of \eqref{eq:eta} let
\begin{align}
 P(x,\mathbf y,r)&=p(T,\sqrt\eta\,r)
       =\eta^4r^8-u(T)(1-z(T)/2)\eta^2r^4+u(T)^2z(T)^2/16 ,
                 \label{eq:P}\\
 Q_{q,k}(s,x,\mathbf y)&=\frac{P(sx,\mathbf y,1+s)}{4s},
 \qquad Q_q^0(s,x,\mathbf y)=\frac{\eta(sx,\mathbf y)(1+s)^2-1}{2s}.
                 \label{eq:Q}
\end{align}
Here $u(T),z(T)$ mean substitution of $T$ for $t$ in
\eqref{eq:zu}. In particular all instances of $T$ become $sxY$
when $x$ is replaced by $sx$.

\begin{proposition}\label{prop:recip}
Both expressions in \eqref{eq:Q} are absolutely irreducible
polynomials over $\Q$ with constant term one, and
\[
              \D(1/Q_{q,k})=B_k E^q,\qquad
              \D(1/Q_q^0)=E^q .
\]
\end{proposition}
\begin{proof}
Since $\eta(0,\mathbf y)=1$ and $p(0,r)=r^8-r^4$,
the first numerator vanishes at $s=0$ and the derivative in $r$
at $x=0,r=1$ equals four. This proves polynomiality and normalization.
The same argument with $r^2-1$ gives the second assertion about
constant terms. The root of $P$ through one is $A(T)/\sqrt\eta$.
The chain rule gives
\[
       \frac{4}{P_r(x,\mathbf y,A(T)/\sqrt\eta)}
                   =\frac{B_k(T)}{\sqrt\eta}.
\]
Apply Lemma~\ref{lem:res} with constant numerator four, and then
\eqref{eq:alg}. The numerator two for $\eta r^2-1$ gives
$1/\sqrt\eta$ in the same way.

For irreducibility it is useful to keep $T$ fixed. The field
$\C(x,\mathbf y)$ equals $\C(T)(\mathbf y)$, where $T$ and the
$y_i$ are independent. Adjoin the splitting field of $p(T,r)$
to the coefficient field $\C(T)$. This extension still has degree
eight after adjoining the independent variables. In the enlarged
field
\[
                    \eta=\prod_{i=1}^q
                    \left(1-\frac{T(1+y_i)^2}{4y_i}\right)
\]
has a simple pole at $y_1=0$. Its square root therefore gives a
further quadratic extension. Every automorphism of the splitting
field extends fixing that square root, by applying it to the two
coefficients in the quadratic basis. Thus $A(T)/\sqrt\eta$ still
has at least eight conjugates. This proves irreducibility of $P$
over $\C(x,\mathbf y)$, and the same pole proves irreducibility of
$\eta r^2-1$ there.

The latter polynomial is primitive in $r$. For $P$ a common factor
of its coefficients would divide both $\eta$ and $u(T)z(T)$.
Each $L_i$ is irreducible because it is linear in $x$ with constant
term one. Modulo $L_i$, the value of $T$ in the fraction field is
$4y_i/(1+y_i)^2$, a nonconstant rational function. It cannot be a
root of the nonzero one-variable polynomial $uz$. This proves
primitivity, hence irreducibility in the polynomial ring.

Finally invert $r-1$. The substitutions $r=1+s$ and $x\mapsto sx$
give an isomorphism to the polynomial ring with $s$ inverted.
Neither starting polynomial is divisible by $r-1$, as is also
clear from irreducibility and its degree in $r$. Thus its image
is irreducible up to a unit in the localization. Removing the
displayed power of $s$ leaves a polynomial with constant term one,
so no factor of $s$ remains. This proves absolute irreducibility.
\end{proof}

For $q=1$ the whole construction uses just
$\eta=1-x(1+y)^2/4$ and $T=xy$. The coefficient of $x^a$ in
$\eta^{-1/2}$ is $\binom{2a}{a}(1+y)^{2a}/16^a$, and taking
$[y^a]$ gives the second central binomial coefficient. In this
case Proposition~\ref{prop:recip}, Lemma~\ref{lem:two} and the
two solution planes prove all assertions of Theorem~\ref{th:sign}
without the open local monodromy theorem. For general $q$ the
bounds in Section~\ref{sec:period} complete the proof.

\section{The curvature blocks of the examples}\label{sec:blocks}

For Theorem~\ref{th:count} we can compute the entire partition.
Use the Legendre column $(v,\theta v)^{\rm t}$. Its system is
\begin{equation}\label{eq:system}
 \theta Z=M Z,\qquad M=
  \begin{pmatrix}0&1\\ t/(4(1-t))&t/(1-t)\end{pmatrix}.
\end{equation}
For each odd prime $p$ this plane has curvature a single nilpotent
block of length two. Indeed the first row determines the second
coordinate, and
\[
               H_p=\sum_{j=0}^{(p-1)/2}\binom{2j}{j}^{\!2}(t/16)^j
\]
is a nonzero solution modulo $p$. The coefficient recurrence of
\eqref{eq:leg} also holds at the first omitted index because
$((p-1)/2+1/2)^2$ vanishes. Thus the curvature has a nonzero
kernel. Its trace is zero because the determinant equation has
the rational horizontal solution $(1-t)^{-1}$, as one sees from
$\operatorname{tr} M$. Here curvature acts on the determinant
by its trace. On a tensor product it acts by the sum of the
curvatures on the two factors, by the iterated product rule
and the vanishing of intermediate binomial coefficients modulo $p$.
This identity passes to exterior and symmetric powers. Finally,
at zero the residue of $\nabla_\theta$ is $-M(0)$, with square
zero and nonzero first power. The residue calculation in the
proposition proves nonvanishing for every odd $p$ in this frame.

For odd $p>q$ the induced operator on $\Sym^q V$ is a single block
of length $q+1$. In a basis where the original curvature sends
$Y$ to $X$ and $X$ to zero it acts as $X\dd_Y$, whose successive
nonzero coefficients are $q,q-1,\ldots,1$.

We justify the reduction of the product system used in
Proposition~\ref{prop:space}. Choose an ordinary algebraic base
point off the discriminant and the poles of the algebraic branches.
Their Taylor coefficients there are algebraic by implicit
differentiation. The branch basis may therefore be chosen over
$\overline{\Q}$, and its Wronskian equation is defined over a
number field. Indeed the branches lie in a finite extension of a
number field function field, and a rational coefficient with
algebraic Taylor series descends by the same finite linear algebra
as in the introduction. A fundamental matrix for this factor
has algebraic entries with nonzero determinant. In the finite
extension containing it, choose a primitive element and exclude
primes destroying separability, denominators or the norm of the
determinant. At each remaining prime the matrix reduces to an
invertible horizontal matrix over a separable extension, since
implicit differentiation commutes with reduction there. Its
curvature is consequently zero.

Finally the $b(q+1)$ successive derivative rows of the product
coordinate, starting with order zero, form an invertible rational
change of frame. A relation would contradict the order proved in
Proposition~\ref{prop:space}. Its determinant stays nonzero away
from finitely many places. Thus the reduced scalar system has the
same curvature blocks as the product system, namely $b$ copies of
the block just computed. Extending the number field did not alter
these ranks, which are detected by minors. This finishes the proof
of Theorem~\ref{th:count}.

\section{Further questions}

Theorem~\ref{th:main} minimizes over rational Taylor inputs with
unrestricted numerator. The examples in Proposition~\ref{prop:recip}
reach the minimum with numerator one and absolutely irreducible
denominator. For a diagonal admitting some such presentation, when
can both conditions be retained at the minimum?

Suppose a nonrational $f$ is a coefficientwise product of finitely
many univariate algebraic series. Its Hadamard grade is the least
number of factors. Their product in separate variables is an
algebraic diagonal input, so the grade is at least $d+1$.
Equality holds for the lattice example above. Does it hold
whenever the grade is finite? The local extraction gives sums of
multivariate algebraic germs. It gives no factorization of their
diagonal coefficients into $d+1$ algebraic sequences.

Can one bound the degrees of a minimum presentation explicitly
in terms of the original number of variables, degrees and
coefficient heights? Corollary~\ref{cor:algorithm} supplies no
such estimate.

For the logarithm-free criterion the starting hypothesis remains
significant. The construction of the initial class in $M_0$ uses
a diagonal presentation. It would be useful to recognize such a
class for a globally bounded D-finite series given only by its
equation and initial coefficients, in the setting of \cite{BSS}.

\end{document}